\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Polynomial-time evaluation of nested fixed points with a small symbolic controller}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\newcommand{\Exp}{\mathbb{E}}
\allowdisplaybreaks[1]

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  A monotone oracle takes $d$ subsets of an $n$-element set
and returns one subset. How much memory does a polynomial-time
algorithm need if it cannot name the elements?
We evaluate arbitrary nested least and greatest fixed points
in deterministic polynomial time with a small uniform controller. Besides oracle calls, the only operations on sets are
Boolean operations and emptiness tests. The controller
uses $d\log^{O(1)}(2nd)$ sets and $O(\log(2nd))$ ordinary bits,
including its stack and retained history. It can also output
a certificate encoded by $O(\log(2nd))$ sets and verifiable
in at most $n$ calls.

The key is an ordered partition of each side of the answer.
For any trial heights, the oracle gives the correct sign
wherever the signed shortfall on a side is largest. This gives a reduction
to sparse integer search. A second algorithm balances pairs
of competing orders. It uses $O(n^2\log(2nr))$ calls in
polynomial space, where $r$ counts runs of like binders,
but may take exponential time. With named states it reads
one chosen bit per call. Either honest transcript yields a
certificate using at most $n$ of its calls.

With $L$ false replies the sharp cost is $\Theta(n^2+nL)$
for one binder with chosen bits and for two alternating binders
with unnamed states. We also treat systems on finite lattices.
Here $N$ counts join generators. Each call returns one chosen
bit, and joins and right sides share the budget of $L$ lies.
If right-side inputs must always be valid, the cost of finding a
single fixed point depends on which extremum we seek. The least
requires $\Theta(N^2(L+1))$ calls and the greatest $\Theta(N^2+NL)$.

\end{abstract}

\section{Which dependency wins?}\label{sec:start}

Two states, $a$ and $b$, depend on one another. State $a$ asks
whether $b$ belongs to $X$. State $b$ asks whether $a$ belongs
to $Y$. In symbols,
\[
  f(X,Y)=\{a:b\in X\}\cup\{b:a\in Y\}.
\]
Take the least fixed point in $X$ first. Starting from the
empty set, $b$ can enter on the first step and $a$ on the second.
Both enter exactly when $a\in Y$. Taking the greatest fixed
point in $Y$ therefore gives both states.

Reverse the nesting, keeping the same choices of least and greatest.
The inner answer now contains both states exactly when $b\in X$.
The outer least iteration never leaves the empty set.

The equations alone allow both answers. The order of the
fixed points decides which dependency can justify the other.
Our question is how to use that order when even the dependencies
are hidden. A single row might accept all sets of size at least
$n/2$. Listing its minimal witnesses can already take exponential
time. The algorithms below only ask for sets.

There is also a storage obstacle. Suppose the states have
no names. One stored set can record a bit for every state,
but how can a controller read a single bit when its only
test is emptiness? The controller will use each block of
states it can already distinguish as one address. When a
reply splits a block, the new address pays for a larger
simulation. The main issue is to fit the numerical search
itself into this growing supply of space.

\subsection{Access and guarantees}

Let $U$ have $n\ge1$ states. A query to a monotone function
$f:(2^U)^d\to 2^U$ supplies the $d\ge1$ arguments and receives
the output set. Monotonicity means that enlarging any inputs
cannot remove a state. We seek the entire set
\[
 W=\theta_d X_d.\,\cdots\,\theta_1 X_1.\, f(X_1,\ldots,X_d).
\]
Here $\mu$ takes the least fixed point and $\nu$ the greatest.
At fixed outer arguments iterate the inner map from $\varnothing$
or $U$, respectively. The sets move in one direction, so at most
$n$ strict changes occur. Induction on the expression shows that
its value is monotone in all remaining parameters.

A run is a maximal string of equal binders. Write $r$ for
the number of runs. Named states use ordinary bit vectors.
With unnamed states the initial sets are $\varnothing,U$.
In addition to oracle calls we allow copying, union, intersection,
complement and emptiness tests. Each set operation costs one step.
In both models $n$ is given in unary and the word is supplied.
We charge all ordinary bit operations, including query preparation.

\begin{statementblock}{Theorem}{main}{Two algorithms for arbitrary alternation}
For arbitrary monotone $f$ and every binder word, the following
deterministic bounds hold in both models.
\begin{enumerate}
\item The set $W$ can be computed in polynomial time in $n+d$.
On named states $nd\log^{O(1)}(2nd)$ bits suffice. With
unnamed states a uniform controller uses $d\log^{O(1)}(2nd)$
sets and $O(\log(2nd))$ ordinary bits. These bounds include
the stack, query preparation and all retained history.
The input is read-only.
\item A separate algorithm computes $W$ in polynomial space using
$O(n^2\log(2nr))$ calls. With named states it suffices to specify
one row before each call and receive only its membership bit.
\end{enumerate}
\end{statementblock}

The first algorithm has a large polynomial degree. The second may
take exponential time to select a question. Obtaining both bounds
at once remains open.

\begin{statementblock}{Theorem}{lower}{The cost of deciding one membership}
Deciding one specified membership requires $\Omega(n^2)$ calls
in each of the following settings, even with error at most $1/3$
and worst-case expected cost.
\begin{enumerate}
\item Named states, one chosen bit per call, one least binder.
\item Unnamed states, full replies, an outer least and an inner
greatest binder. The specified singleton is supplied.
\end{enumerate}
With up to $L$ adversarially corrupted calls the sharp cost
in both settings is $\Theta(n^2+nL)$. The upper bound recovers
the whole answer. With named
states and full replies, the same two binders require
$\Omega(n^2/\log(2n)+nL)$ calls under the same error criterion.
\end{statementblock}

\subsection{The comparison}

Arnold, Niwi\'nski and Parys~\cite[Problem 1.1 and Corollary 3.7]{anp}
give a quasipolynomial black-box algorithm. Jha and
Chalasani first analyzed a hard family~\cite{jc}.
Their revision~\cite[Theorem 3 and Corollary 12]{jctwo}
proves $O(n^2\log(nd+2))$ full queries with exponential
local work and gives polynomial work using a recent
contraction theorem. They also describe partition restarts
in their discussion of symbolic algorithms.

For parity games Chatterjee et al.~\cite{symbolic} already
use $O(d\log n)$ sets with quasipolynomially many symbolic
operations. We seek polynomial time on arbitrary monotone
bodies while also charging the controller.

Charging the controller changes the space question. A single
stored set can hold one bit for every block we have distinguished,
but a polynomial-length history can still require too many sets.
We restart the numerical search at selected depths and compute
each price by scanning the surviving history. This gives the
simultaneous time and storage bounds asked for in
\cite[Problem 2]{jctwo}. Appendix~\ref{sec:memory} also recovers
a certificate without keeping the transcript.

The separate query bound admits a direct comparison.
Identifying adjacent equal binders gives the dependence on
$r$ in either approach. The direction test in
\cite[Corollary 7]{jctwo} reads one chosen bit per call.
Even polynomial space follows by recomputation in their search.
We give the details below to distinguish that guarantee
from the simultaneous bounds. Achieving near-quadratic
queries and polynomial time together remains open.

Parys~\cite[Theorem 1.3]{parys} states the lower bound
$\Omega(n^2/\log(2n))$ for deterministic evaluation with honest
full replies on named states. We give one distributional
argument for the three access models. The logarithmic loss in
the named full-reply case comes from hiding logarithmically many
choices in each group.

Our numerical search builds on the price method of
OpenAI~\cite[Sections 6 and 9]{openai}, Fearnley's presentation
of hidden-vector search~\cite[Section 3]{fearnley} and the analysis
of small sets of offers by Hajiaghayi and Mittal~\cite[Sections 7--9]{hm}.
Asadi, Chatterjee, Ibsen-Jensen and Totzke~\cite[Theorem 2.5]{asadi}
already prove a simultaneous search theorem for sparse integers.
Our contribution to the time bound is the reduction from nested
set queries. We construct an ordered partition of each answer
region whose heights force the required comparisons. The algorithm never
receives either order. One can invoke their
theorem directly. Appendices~\ref{sec:engine}
and~\ref{sec:pricing} give the search proof specialized to our lists.

\paragraph{Recomputing the earlier search.}
In the halving proof of \cite[Lemmas 8 and 11]{jctwo}, enumerate
the affine selections repeatedly. Their fixed points have
polynomial bit length by the determinant formula. Ignore
duplicates by checking earlier selections and test survival
against the stored centers and signs. It remains to find a
halving center without storing all these points.

On the unit cube each distance $\|x-c\|_\infty$ is the maximum
of the $2n$ affine forms $\pm(x_i-c_i)$. Their within-point
ties subdivide the cube into cells on which the sum of
distances is affine. Some minimizing center is therefore a
vertex. Enumerate intersections of $n$ independent tie or
cube boundary planes. Again the coordinates have polynomial
bit length. At each vertex try every nonzero sign direction
in $\{-1,0,1\}^n$ that stays in the cube for a short step.
Count surviving candidates that agree with this direction
at every farthest coordinate, excluding the vertex itself.
Accept a vertex if each count is at most half the population.
A minimizer passes because a short step toward more than half
would decrease their distances at unit speed and increase
all others at speed at most one. Thus no sum of rational
distances need be stored. Only after this search does the
algorithm query the actual direction. There are polynomially
many rounds, though a round may take exponential time.

\subsection{Two uses of the same witness}

For the opening example, give $b$ a head start over $a$.
Make the lead larger than the cost of the least dependency,
yet smaller than the credit of the greatest one. Both rows
can now pass a strict comparison. Section~\ref{sec:order}
constructs such heights at every depth.

First suppose we try to guess all heights at once. On each side,
some states fall furthest short of their targets. We cannot
identify those states, but one test at each row gives the
correct sign at all of them. Section~\ref{sec:search} uses this fact to obtain
polynomial time. The same proof works with a hidden binder
word of length given in binary if the oracle accepts a short
description of each query.

For the smaller query bound we keep all possible lists. The
obstacle is that two lists can disagree at one row while a
third disagrees elsewhere. Section~\ref{sec:match} brings
many disagreements to a common row. Its questions also
work for systems on finite lattices.

Section~\ref{sec:cert} recovers the orders from either honest
transcript. At most $n$ of the original calls certify the
answer, and this is sharp. Section~\ref{sec:lower} explains
why finding those calls can take quadratically many queries
even for one bit of the answer. Finally, Appendix~\ref{sec:legality}
shows how a false join breaks the symmetry between least and
greatest fixed points when every input must be valid.

\section{One test per state}\label{sec:order}

We first remove a redundancy in the word. For two adjacent least
binders and fixed outer parameters, write $F$ for the expression
inside them. Put $g(x)=\mu y.F(y,x)$. Then $\mu g$ is fixed
by $x\mapsto F(x,x)$. Conversely, if $F(z,z)=z$ then
$g(z)\subseteq z$, so every iterate of $g$ from $\varnothing$ stays in $z$
by monotonicity. Hence $\mu g\subseteq z$.
Thus identifying the arguments preserves the answer. Complementing
sets gives the greatest case. We now number the compressed
arguments $1,\ldots,r$ from inside out. A query copies each
argument throughout its run.

\subsection{The order behind the example}

Let $Q$ be a power of two greater than $4n$ and at most $8n$.
Give argument $j$ a signed value
\[
 c_j=\begin{cases}
       Q^j&\text{for a greatest binder},\\
      -Q^j&\text{for a least binder}.
     \end{cases}
\]
At a row $v$ allow a dependency on $w$ in argument $j$ when
$t_v<t_w+c_j$. In the opening example $c_1=-Q$ and $c_2=Q^2$.
Take $t_a=1$ and $t_b=1+2Q$. Compare the iteration
with the certificate it leaves behind, starting with $Y=\{a,b\}$.
\[
\begin{array}{c|c|c|l}
 \text{inner step}&X\text{ after step}&\text{new dependency}
    &\text{permanent check}\\ \hline
 1&\{b\}& b\xrightarrow{Y}a &1+2Q<1+Q^2\\
 2&\{a,b\}&a\xrightarrow{X}b&1<1+2Q-Q
\end{array}
\]
Read the final column from the bottom up.
The first inequality justifies $a$ using a state already
obtained. The second lets $b$ use a state yet to come.
If the binders are reversed, the required lead of $b$ over $a$
would exceed $Q^2$ and be less than $Q$.

\subsection{Lists and their tests}

Use sign $h=+1$ for membership. For nonmembership take $h=-1$,
swap the binders and use the dual function
\[
 f^*(X_1,\ldots,X_r)=U\setminus f(U\setminus X_1,\ldots,U\setminus X_r).
\]
Complement exchanges the two iterations at each step. Thus the
dual answer is exactly $U\setminus W$.

A list orders a nonempty support $S\subseteq U$ in blocks,
allowing ties within a block. Label each gap by an index
$q\in\{1,\ldots,r\}$. Start at height $Q^{r+1}$, subtract
$2Q^q$ at that gap, and give every state in a block its height.
All heights remain positive. At $v\in S$ the test consists of
the sets
\begin{equation}\label{eq:list}
 T_j(v)=\{w\in S:t_v<t_w+h c_j\}.
\end{equation}
A list passes if all its rows accept these tests in its orientation.

For an empty answer region use the empty list as a vacuous
certificate. Only nonempty lists enter the search.

We will need only the following rule for reading a list.
A tied destination receives precisely the indices with $h c_j>0$.
Between distinct blocks let $q$ be the largest intervening label.
The height difference lies in $[2Q^q,Q^{q+1})$, since there are
fewer than $n$ gaps. Consequently an earlier destination receives
all indices through $q$ as well as the favorable indices above
$q$. A later one receives only the favorable indices above $q$.
Deleting states and taking the maximum over each resulting gap
therefore preserves all columns among retained states.

\begin{statementblock}{Lemma}{lists}{Sound and complete certificates}
Each nonempty answer region has a passing list on the whole region.
Every passing list lies in its own region.
\end{statementblock}

\begin{namedproof}{Lemma}{lists}{Proof}
Work in the orientation being proved. With no binders put
all returned states in one block. For an outer greatest binder,
freeze its final set and take the inner list on that set.
The new argument is available everywhere on the support,
as all gaps have smaller labels.

For an outer least binder write $Y_0=\varnothing$ and let
$Y_k$ be the inner answer with outer argument $Y_{k-1}$.
Keep only the new states $Y_k\setminus Y_{k-1}$ of that inner
list. Concatenate these pieces in order of entry, separating
them by the outer index. Within a piece the inner tests are
unchanged on its members. All earlier pieces are available
at every index, including the outer one. This supplies every
deleted destination that was needed. Monotonicity proves passage.

For soundness suppose two opposite passing lists meet.
At every common row their tests share some pair $(j,w)$.
Otherwise the positive test is contained in the complement
of the dual test, contradicting the two replies. Adding the two
strict inequalities in~\eqref{eq:list} cancels $c_j$ and gives
\[
 t_v^++t_v^- < t_w^++t_w^- .
\]
The destination is common too. Choose a common row of maximum
sum to obtain a contradiction. The two lists just constructed
cover $U$, proving the assertion for every passing list.
\end{namedproof}

\section{Finding the answer in polynomial time}\label{sec:search}

We know that a good list exists. How can we find the answer
without guessing the list? Attach a trial height to each state.
We cannot see how far a trial height falls short of its target.
On each side the oracle gives the correct sign at every state
where this shortfall is largest.

\subsection{A reliable answer at the largest error}

A price $x_v$ is an integer attached to state $v$.
For each row $v$ ask whether it belongs to the reply on
\begin{equation}\label{eq:price}
 X_j(v)=\{w\in U:x_v<x_w+c_j\}.
\end{equation}
Write $L_v(x)=+1$ for yes and $-1$ for no.
All labels together cost at most $n$ calls. The tuples
are nested in order of the prices.

For either nonempty true support $S$ fix its list of sign $h$.
The target entries are $b_i=h t_i$ for $i\in S$.
Define the surplus and its maximum by
\[
 d_i(x)=h(b_i-x_i),\qquad D(x)=\max_{i\in S}d_i(x).
\]
We want $D(x)\le0$ for both signs. This makes prices positive
on winners and negative on losers, since every $t_i$ is positive.

If $i$ attains the maximum, then for each required $(j,w)$,
\begin{align*}
 h(x_i-x_w)&\le t_i-t_w\\
           &<h c_j .
\end{align*}
For $h=+1$ the test in~\eqref{eq:price} includes the required
pair. For $h=-1$ it excludes it. In either case $L_i(x)=h$.
All other labels can be arbitrary for the argument below.

\paragraph{The short route to polynomial time.}
For readers using the sparse search theorem of
Asadi et al.~\cite[Theorem 2.5]{asadi}, the reduction is now
almost complete. A hypothesis consists of one sign $h$ and
an integer vector $b$. At every integer price, each coordinate
of maximum nonnegative surplus must report $h$, regardless of
the sign of $b_i$. Their algorithm finds one price making all
surpluses nonpositive for every such hypothesis within the
sparsity bounds. Time is polynomial in dimension, the number
of signed binary powers per entry and the bit length of the
largest allowed exponent. Query prices and the result use
lists of signed powers with binary exponents. The time bound
excludes the cost of answering the queries, which we account
for separately.

Put $B=Q^{r+1}$. Extend the target for sign $h$ by $-2hB$
outside $S$. Override the labels by $+1$ at $x_i\le-2B$
and $-1$ at $x_i\ge2B$. An outside entry can have nonnegative
surplus only at its correct boundary. Inside $S$, the wrong
boundary has negative surplus, and the interior case was just
proved. Each entry uses at most $n$ signed powers by the list
construction. The outside value needs just one. The largest
exponent we need to allow is $(r+1)\log_2 Q+1$.

One search serves both signs. A feasible price must satisfy
$x_i\ge t_i>0$ on winners and $x_i\le-t_i<0$ on losers.
Only the signs of the returned prices matter. To compare a sum of $m$ signed
powers with zero, split the sorted exponents at gaps larger
than $\lceil\log_2(2m)\rceil$. In each group subtract the least
exponent and add directly using $O(m\log(2m))$ bits.
The highest nonzero group dominates the total of the lower ones.

\subsection{Recovering the answer without names}

For unnamed states run the bit algorithm on the current observed
blocks, initially just $U$. Expand inputs by unions. If any
reply splits a block, refine it and start again. There are fewer
than $n$ restarts.

Why does a completed run give the right set? On a block input
define two maps. The lower map returns blocks contained in the
reply, the upper map blocks meeting it. Both are monotone.
Their expanded values bound the true answer from below and
above. Indeed the bounds hold for one query on ordered inputs,
and iterating the three maps from their respective extremes
preserves the inclusions through each binder. On a completed
run both maps gave identical replies on every query, so the
algorithm solved both with the same output. This proves
the time bound in Theorem~\ref{thm:main}.

\subsection{When the binder word is hidden}\label{sec:binary}

An ordered test uses much less information than an arbitrary
tuple. Give $d$ in binary. At each destination the query now
specifies a final segment of the labels
\[
 -d,\ldots,-1,1,\ldots,d.
\]
For a fixed hidden word, argument $j$ uses label $+j$ for a
greatest binder and $-j$ for a least one. It contains the
destinations whose segments contain that label. We call such
a query a cut. With unnamed states specify one endpoint per
block of a stored partition.

\begin{statementblock}{Corollary}{binary}{Evaluation from cuts}
The cut oracle determines the answer in polynomial time in
$n+\log(2d)$. Separately, $O(n^2\log(2nd))$ calls suffice in
polynomial space. Both algorithms extend to every monotone
table on cuts.
\end{statementblock}

\begin{namedproof}{Corollary}{binary}{Proof}
Use two binders per index, a least followed by a greatest
in inside-out order. Their costs are $-Q^{2j-1}$ and $Q^{2j}$.
These costs increase in label order. Extend the table to
arbitrary tuples of the $2d$ arguments by taking the union
of the replies to cuts contained in the tuple. This monotone
extension agrees on cuts. We use it only to define the answer.

In fact every monotone extension gives that answer. Positive
list tests are cuts, and negative list tests become cuts on
taking complements. Hence the same two lists certify every
extension. For a hidden word one extension simply ignores the
unused argument in each pair. A binder of an ignored argument
acts on a constant, so we recover the original value.

The queries in~\eqref{eq:price} are cuts too. Binary search
on the ordered costs finds each endpoint. The sparse search
uses at most $n$ signed powers per target entry and an exponent
bound $(2d+1)\log_2 Q+1$. The same grouping
argument handles the comparisons without expanding the powers. The query bound follows from the next section
with gap indices in $[2d]$. Unions of cuts are cuts.
\end{namedproof}

\section{Paying for disagreement}\label{sec:match}

There is no need to identify a particular passing list.
As soon as the surviving lists of opposite signs have disjoint
supports across signs, the union of the positive supports is
the answer. Indeed the two true regions still have their lists.
One may ignore an empty region throughout.

Start with all lists of each sign. A positive list predicts
one at row $v$ on input $X$ if $v$ belongs to its support
and $T(v)\subseteq X$ componentwise. A negative list predicts
zero if $v$ belongs to its support and $T(v)$ misses $X$ in
every argument. Delete a list on a contradicted prediction.
Monotonicity protects every passing list.

\subsection{Why two moves suffice}

Let $M$ count pairs of opposite surviving lists whose supports
meet. A question distinguishing one such pair is easy to find
by Lemma~\ref{thm:lists}. The problem is that $M$ can be
exponential. We need a question that works for many pairs.

Give each list one copy for every pair in which it occurs.
Assign each copy to a state of its support, keeping equal
numbers of both signs at each state. Such an assignment exists
because each pair can start together at a common state.
Among all balanced assignments maximize the sum of the heights
of the assigned states, each measured in its own copy.

\begin{statementblock}{Lemma}{move}{Separation at a common row}
At a state $v$, every assigned positive test misses every assigned
negative test. The two copies need not come from the same pair.
\end{statementblock}

\begin{namedproof}{Lemma}{move}{Proof}
A shared $(j,w)$ would let us move both copies from $v$ to $w$.
One count of each sign leaves $v$ and one of each arrives at $w$.
Balance requires equality of the two counts, not fixed totals.
The positive copy gains more than $-c_j$ and the negative copy
more than $c_j$. The sum strictly increases, even if one copy
moves downhill.
\end{namedproof}

Some state has at least $M/n$ copies of each sign. At that state
ask the union of the assigned positive tests. A zero
contradicts every assigned positive copy. A one contradicts
every assigned negative copy because the union misses its test,
so the complement contains that entire dual test. Either answer
therefore deletes at least $M/n$ pairs.
In counting a deleted sign we count at most one copy per pair.

Each side starts with at most $(2nr)^{2n}$ lists. Indeed one
may specify a block number or absence for every state and a
label for every gap. Reducing $M$ by a fraction $1/n$ each
time takes $O(n^2\log(2nr))$ questions, including the immediate
termination for $n=1$.

\subsection{A nested batch}

There is a stronger choice when questions can be asked in
parallel. Draw an arrow $v\to u$ if a positive test assigned
at $v$ meets a negative test assigned at $u$.
A directed cycle would give a balanced improvement. For each
arrow move the two witnessing copies to their common destination.
Indeed the two gains sum to
$(t_w^+-t_v^+)+(t_w^--t_u^-)>0$ even for distinct sources.
On a simple cycle each source loses one copy of each sign,
no copy moves twice, and every move of a pair raises the sum.

In topological order ask at each row the union of the positive
tests assigned there or later. No such test meets a negative
test at the row in question. The inputs decrease by inclusion.
Each row loses at least one whole sign of assigned copies, so
at least $M$ copies are contradicted. A pair has two copies,
hence at least half the pairs disappear. This gives
$O(n\log(2nr))$ batches of at most $n$ chosen-bit calls.

\subsection{Sharing joins across a batch}

Suppose each variable $i$ ranges over its own finite lattice $L_i$.
There is one monotone right side $f_i:\prod_j L_j\to L_i$
per variable. Eliminate variables in order by their prescribed
least or greatest fixed points, substituting the values into
all equations. We want all final values.

Represent $x\in L_i$ by the mask of members below it in a
supplied join-generating family of size $m_i\ge1$.
Put $N=\sum_i m_i$. Ask either for the join of a subfamily
or for a right side on valid encodings. Even if each call returns
only one chosen output bit, $O(N^2\log(2N))$ calls suffice.

First work on the product lattice. Give each binder a whole
tuple $Z_i$, but feed only its coordinate $i$ to the vector
of right sides. At elimination $i$ the current map therefore
has the form $Z\mapsto R(Z_i)$ with the remaining inputs fixed.
Its fixed points correspond in order to solutions of
$y=R(y)_i$ by projection and the inverse $y\mapsto R(y)$.
Taking the prescribed extremum both solves that equation
and substitutes its value in every output. Induction gives
the entire solution.

Encode each tuple by $E$ and decode arbitrary masks by joins
using $D$. Both maps are monotone and $DE$ is the identity.
Decode inputs before applying the tuple map and encode its output.
At each elimination the fixed points of $EgD$ are precisely
the encodings of the fixed points of $g$, in the same order.
Thus the reduction works on all $N$-bit masks.

Why does decoding not cost a factor of the number of variables?
In a nested batch the masks read at coordinate $i$ form a chain
of at most $m_i+1$ terms. With full joins we can decode each
once. With bit replies binary search for each change would
cost a further logarithm. We now remove it.

\paragraph{Predict closed masks.}
On the $N$ diagonal bits the join operation $C=ED$ is
extensive, monotone and idempotent. A mask is legal for
a right side precisely when $C(Y)=Y$. A positive list requires
a lower bound on the legal input, its test on the diagonal bits.
A negative list requires an upper bound, the restriction of
the complement of its test. Let each negative list guess a
superset $D_v$ of each such upper bound, claiming that it is
closed and row $v$ rejects there. The true list can take the
closures, since decoding a closure leaves the join unchanged.
On legal inputs predict yes above the positive test and no
below the negative declaration. At batch end discard each list
with a refuted declaration or a contradicted prediction.
The upper bounds are nested in height order, so
require nested guesses in that order. There are at most
$(N+1)^N$ choices, by the first appearance of each bit.

Assign copies as before, using the original tests. In topological
order, every negative copy at or before a row has a guessed
mask containing all positive requirements there and later.
We want to test these rows on decreasing closed masks.
If a guess prevents this, we can charge for proving it false.

\paragraph{Choose what to omit.}
Start at the all-ones mask $Y$. Let $\delta=M/(8N)$.
At each row consider the negative copies assigned so far,
including this row, except those already refuted by closure.
Write $H(A)$ for the number whose guessed mask at their
assigned row contains $Y\setminus A$. Choose
\[
 A\subseteq Y\quad\text{maximizing}\quad H(A)-\delta |A|,
 \qquad X=Y\setminus A.
\]
Every positive requirement still to be tested is in $X$.
Indeed it was in $Y$ by induction, and restoring any omitted
required bit would save its fee without losing a counted copy.

Read $C(X)$ only on $A$. All other bits are known from
$X\subseteq C(X)\subseteq Y$. Let $F=C(X)\setminus X$.
Refute every counted copy whose guess omits a bit of $F$.
Such a guess cannot be closed. By comparison with $A\setminus F$
we refute at least
\[
 H(A)-H(A\setminus F)\ \ge\ \delta |F|
\]
copies. Replace $Y$ by $C(X)$ and test the row there.
Save the row replies until the end of the batch.

\paragraph{Account for every omission.}
Let $R$ count each negative copy once if a scan refutes the
declaration for its assigned row. Keep the other copies in play
even when they share that list. Delete whole lists only at
batch end.
Bits read and not restored disappear permanently. Thus
$\sum_i|A_i|\le N+R/\delta\le9N$, with $i$ indexing the rows.

A never-refuted negative copy misses its prediction if its
guess fails to contain the closed mask at its assigned row.
At the final row at most $\delta N$ such misses persist,
by comparison with omitting all of $Y$.
Suppose a miss first disappears at row $i+1$.
The guess did not contain $X_i$, since otherwise it would
have been refuted or contained its closure. It now contains
$X_{i+1}$, hence also $X_i\setminus A_{i+1}$.
Comparing $A_i$ with $A_i\cup A_{i+1}$ at step $i$ charges
at most $\delta |A_{i+1}|$ such copies. Total misses are
at most $2\delta N+R$.

If $R\ge M/4$ we have eliminated at least that many pairs.
Otherwise fewer than $M/2$ predictions miss. Balance then
gives at least $M/2$ contradicted or refuted copies, hence
at least $M/4$ eliminated pairs. The extra guesses leave
$\log M=O(N\log(2N))$ initially.

For polynomial space search the decision tree to depth
$10N$ by depth-first enumeration. Each of $N$ steps chooses
a submask of the last closed mask, reads its closure on the
omitted bits and tests one row there. Require the pair decrease
on every reply branch. Even on inconsistent branches the
count uses only $F\subseteq A$ and the replacement $Y=X\cup F$.
At a leaf replay the transcript on one pair at a time, discarding
guesses invalidated by closure or contradicted by a row.
Recompute the winning continuation after each reply.
The polynomial-time algorithm can separately use the
encoding by reading all bits.

\subsection{When states cannot be named}

The block of an observed partition and a tie in a list are
different objects. A tie describes a proposed proof.
An observed block consists of states that the algorithm has
yet to distinguish. Initially there is one observed block.

Write lists on $n$ abstract positions. A description also
allocates the positions in order to the observed blocks in
nonempty consecutive intervals. Their hypothetical lengths
need not agree with the true sizes. A pair now counts if
its supports touch a common observed block, even at different
positions.

Assign each copy to a supported position and balance counts
by observed block. Project a test to blocks by including
a block if it contains any required position. A shared
projected dependency permits the same improvement as before.
Both new positions lie in their own supports. They may differ,
since they are in the same
destination block. The calculation adds the two height gains
within their respective copies. It needs only the same index $j$.

Query the unions of the indicated blocks. If a tested block
gives a uniform reply, a contrary prediction at any supported
position in that block deletes the description.
If a reply splits a tested block, interrupt the batch, discard
its feedback and replace the block in place by its two nonempty
parts, inside the reply first. Two emptiness tests suffice.
For each surviving description try every cut of the old interval
into two nonempty intervals. This multiplies $M$ by at most
$n^2$, since disjoint projected supports cannot become incident.
There are fewer than $n$ splits. The additional logarithmic
cost is therefore $O(n\log(2n))$ successful batches.

To see why a true list survives, order the actual states
according to the final refinement, arbitrarily inside final
blocks. Every earlier block is an interval in that order.
The true lists in this numbering have a surviving choice at
each split. Projecting a requirement only enlarges its set,
so a uniform reply cannot contradict a true prediction.
When $M=0$, no block can contain both a winner and a loser.
Taking the union of the positive blocks gives $W$.

\paragraph{Space.}
The optimizing assignment proves existence. It is unnecessary
to store it. Enumerate candidate questions, or nested batches,
and count surviving pairs that each possible vector of uniform replies
would delete. Stop at the proved guarantee. To test survival,
enumerate descriptions one pair at a time and replay the
history using the coarser intervals at each earlier step.
An allocation determines its ancestors by merging intervals.
The history, one batch, two descriptions and the counters all
have polynomial bit length. This proves the space assertion
and also explains the time limitation.

\subsection{How much does a false reply cost?}

Return to the Boolean oracle. Allow up to $L$ false replies,
where $L$ is given. We postpone the effect of false joins
until Appendix~\ref{sec:legality}. Start each
list with weight one. Halve its weight once per reply
contradicting at least one prediction. Give a meeting pair the
product of its two weights and let $M$ be their total.
The single-row proof applies after clearing denominators.
At least $M/n$ of pair weight is affected, and the affected
weight at least halves. Hence each uniform reply reduces
$M$ by a fraction at least $1/(2n)$.

In the unnamed model inherit the weights on a split and ignore
the answer that caused it. Even a false split is a partition
of the actual set, so the same factor $n^2$ suffices.
Stop at $M<2^{-2L}$ and use only descriptions of weight at
least $2^{-L}$. Each nonempty true region has a list charged
at most $L$ times. No qualifying opposite pair meets. This proves the bound
\[
 O\bigl(n^2\log(2nr)+nL\bigr)
\]
with space polynomial in $n+d+L$.

The extra term is necessary even with full replies.
With one least binder let row $i$ accept when all labels
$1,\ldots,i-1$ are present. Removing only its minimal accepting
input keeps that row monotone and prevents the last state from
entering. On the honest original execution, each of these $n$
distinct inputs must therefore be asked at least $L+1$ times.
Otherwise the changed oracle could imitate that transcript.
For the two-binder case simply ignore the inner argument.

This also gives $n(L+1)/3$ in expectation at error $1/3$.
Couple the original and each changed input with the same
random coins. Let the changed input imitate the first $L$
replies at the critical point. The outputs must differ with
probability at least $1/3$, requiring an $(L+1)$st visit on
the original run. Sum over the distinct points.

\section{Which calls prove the answer?}\label{sec:cert}

A verifier with two lists can test one row per state.
A solver may have asked entirely different questions.
We show how to select the evidence from the calls it actually made.

\begin{statementblock}{Theorem}{extract}{A certificate inside the transcript}
From either honest execution in Theorem~\ref{thm:main} one can
extract two certifying lists and at most $n$ observations
from the transcript that justify all their tests. Extraction
takes polynomial time in the recorded data and the input length,
with no further oracle calls. This includes Corollary~\ref{thm:binary}.

For unnamed states retain the stored partition and the set
arguments. One uniform observation per final block suffices.
\end{statementblock}

\begin{namedproof}{Theorem}{extract}{Proof}
Take singletons as blocks in the named model. In the unnamed
model retain each uniform bit used by the algorithm. When a
reply splits a tested block, record one on the part inside the
reply and zero on the other. Carry these observations down to
all final subblocks. Thus every input is a tuple of block unions.
We need no information about unused parts of a reply.

\paragraph{Complete the transcript from below.}
For each row keep its recorded yes inputs. Let the row accept
exactly those tuples containing at least one of them.
This rule agrees with every recorded bit by monotonicity.
On the underlying states, apply the same containment tests
and output whole blocks. The resulting oracle replays the run,
including all tested splits. Its iterates stay on block unions,
so its answer on the final blocks is precisely the reported set.

Do the same for the dual using recorded no inputs with their
arguments complemented. Complementing this completion back
also replays the run. In the cut model use the doubled word
and the extension in Corollary~\ref{thm:binary}. In particular,
the replay need only be monotone on cuts.

\paragraph{Prune each side separately.}
Delete a recorded yes input from its row whenever the answer
of this explicit completion stays the same. One pass suffices.
Further deletions can only shrink the answer, so a failed
deletion will still fail. Each decision uses the polynomial
algorithm on the records alone. For the dual of a cut table,
complement back to ordinary cuts for this solve and then
complement the answer.

Take a passing list for the remaining answer. Each row of its
support has some remaining input contained in the list test.
Keeping only one such input per supported row preserves the
list and hence the answer. Minimality shows that these are
exactly the remaining records. In particular each retained input
uses only destinations in the support.

\paragraph{Recover the order.}
Draw an arc $v\to w$ for each dependency of the retained input
at $v$. It suffices to keep the index $j$ minimizing $h c_j$
on each ordered pair. This is the hardest comparison to satisfy.
On a cut it is read from one endpoint.

For every unfavorable index $i$ (one with $h c_i<0$), no
arc of index $i$ lies on a cycle of indices at most $i$.
Indeed summing the list inequalities around a simple such
cycle would give a positive sum of signed costs, whereas
$-Q^i$ outweighs all the smaller terms together.

Start with one block on the support. Process the unfavorable
indices present on arcs in decreasing order. Inside each current
block take the strongly connected components of arcs of index
at most $i$. Place them in reverse topological order, with
destinations first, and label new gaps by $i$.
An arc of index $j$ separated at $i\ge j$ points to an earlier
block. If still together after all such steps, it must be
favorable, and all later gaps are smaller than $j$.
The reading rule of Section~\ref{sec:order} now includes every
required dependency. There are at most $n^2$ relevant indices.

For unnamed states expand each block back to a tie of its members.
Containments and uniform replies justify the expanded tests by
the same reading rule. This certifies the answer using stored
sets. The retained calls need not generate those sets from
scratch.
\end{namedproof}

The chain in Section~\ref{sec:match} needs all $n$ distinct
inputs even to certify the last membership. For any given
word use just one argument, dualizing if it is greatest.
Thus the worst-case size is exact even with full replies.

\section{How much can one reply reveal?}\label{sec:lower}

A query may return a long prefix of a hidden list. Most of that
prefix can be information the algorithm already has. To hide
the rest we use three versions of the same experiment.

\subsection{A list with a missing last entry}

Begin with $N$ labels. Draw $m=\lfloor N/16\rfloor$ distinct
letters uniformly without replacement. Use either this list
or the list with its last letter deleted. For $|Y|\le m$ let
$G(Y)$ consist of the letters through the first one outside
$Y$, taking the whole list if there is no such letter.
For larger $Y$ return every label.

Enlarging $Y$ can only extend a prefix. Least iteration adds
one letter at a time until it reaches the chosen list.
An extra state, ignored on input, tests $|Y|\ge m$ on the old
labels. Its final membership distinguishes the lengths.

Fix the coins of a solver on the long input. Keep a prefix
revealed to the analysis, initially empty. A small query
testing an unrevealed letter makes a discovery if that letter
occurs in $G(Y)$. Reveal the list through that letter. Otherwise
the reply can be simulated from the exposed prefix alone,
answering zero on a missed guess. Membership of a previously
revealed letter depends only on its predecessors.

\subsection{Making a full reply behave like a single bit}

Replace each label $i$ by a pair $P_i$ with one designated
member $w_i$. Supply the pairs as sets, in order, without
identifying their members. Use $w_i$ for each occurrence of
$i$ in the list. Count both members in $|Y|$ and return the
whole paired universe for $|Y|>m$.

A solver might try every pair at once. To prevent this, an
earlier complete pair in the inner argument masks the reply
on every later pair. Put
\begin{align*}
 E(X)&=\bigcup_{j:\,\exists i<j,\ P_i\subseteq X}(X\cap P_j),\\
 f(X,Y)&=(X\cap G(Y))\cup E(X).
\end{align*}
Use $\mu Y.\nu X$ and the same extra output row. If needed
add one inert state so that $N=\lfloor(n-1)/2\rfloor$.

The mask leaves the greatest fixed point unchanged. Indeed
$G(Y)$ is fixed. For small $Y$, suppose $X\subseteq f(X,Y)$
contains a member outside $G(Y)$. Take such a member in the
earliest possible pair. Returning it via $E(X)$ would require
an earlier complete pair in $X$, which itself contains an
outsider. This contradicts the choice. For large $Y$ the claim
is immediate. The outer iteration is therefore unchanged.

Every unexposed pair remains intact. Boolean set operations
cannot split it. On a small query consider the first unexposed
pair included in $X$, if one exists. All later pairs in $X$
are masked. Test only this candidate for a discovery, even if
an earlier exposed pair already masks it. A discovery exposes
its prefix as before. Now the full reply can be simulated,
preserving the assertion about intact pairs. On large queries
the paired reply is just $X$.

\subsection{When the solver can separate every pair}

With named states the solver can partition the universe into two
sets cutting every pair. Using each set as $X$ and taking the
union recovers $G(Y)$ in two calls. To see what remains hidden,
replace a single letter by a packet that must be guessed together.

Keep $N$ ordered pairs. Take $k=\lceil\log_2 N\rceil$,
$m=\lfloor N/(32k)\rfloor$ and $M=km$, for sufficiently large $N$.
At each of $m$ steps choose uniformly a window of $k$ consecutive
pairs among those still unused, skipping previously used pairs.
Choose one member of each independently and fairly. The chosen
members form a packet. Retire the pairs in its window.

Use the same two lengths. On small inputs $|Y|\le M$ let
$G(Y)$ be the union through the first packet not contained in
$Y$, or the entire union if none. The paired reply is
\[
 E(X)\ \cup\
 \bigcup_{\substack{A\ \text{a packet}\\ A\subseteq G(Y),\ A\subseteq X}} A.
\]
For larger $Y$ reply $X$. Use threshold $M$ for the extra
state. Both rules are monotone. As before $G(Y)$ is fixed
on small inputs, and the earliest outsider argument excludes
a larger postfixed set. The outer iteration adds one packet
per step.

On large queries expose nothing. On small queries let the
boundary be the first complete pair in $X$, or the
end if none exists. Reveal through the last fresh packet
contained in both $X$ and $G(Y)$ that meets a pair at or
before the boundary. If none exists, expose nothing.
This suffices to simulate the reply because every contribution
strictly beyond a complete pair is already in $E(X)$.

For a fixed query and a fresh packet, at least $N/2$ window
starts remain. The probability of being contained in $Y$ is
at most $2M/N$, since the first pair must meet $Y$.
The probability of being contained in $X$ and reaching the
unmasked part is at most $6/N$. To see this, sum the chances
over possible starts before dividing by their number.
Windows strictly before the boundary contribute at most
$N2^{-k}\le1$. A window meeting the boundary with $j$ earlier
pairs contributes at most $2^{-j}$. There is at most one such
window for each $0\le j<k$, and their total is at most two.
If the boundary pair is already retired, a window crossing
its location still has at most one start for each such $j$.
All later windows are masked.

\subsection{One count for the three experiments}

A discovery jumping $a$ entries needs the preceding $a-1$
fresh entries to lie in $Y$. The last must meet the discovery
test. For a single letter the two conditional probabilities
are at most $m/(N-m)$ and $1/(N-m)$, respectively.
For packets we just bounded them by $1/16$ and $6/N$.
Thus $1/8$ and $6/N$ suffice in every case.

The conditioning here needs care. Fix the solver coins.
Prescribe $s$ discovery
times among $q$ calls on the long input and positive jump
lengths summing to $m$. Pad short runs by empty tests.
Simulate the intervening misses without imposing any restrictions
on unseen letters. At each prescribed discovery expose just the
specified number of entries and check the necessary conditions
above. Ignore whether a still later entry would also have been
exposed. Every actual record passes these checks. Thus the
unexposed suffix is sampled using only the prefix, without
conditioning on negative replies.

Summing over times and compositions gives
\begin{align*}
 \Pr(\text{reach }m\text{ by }q)
 &\le \sum_{s=1}^m\binom qs\binom{m-1}{s-1}
          8^{-(m-s)}(6/N)^s\\
 &\le 4^{-m}(1+48/N)^q .
\end{align*}
For $q=\lfloor mN/128\rfloor$ this tends to zero, also after
averaging over the coins. Couple the two lengths using the
same sample and coins. Their replies agree until the last
entry is exposed. Correctness with probability at least $2/3$
on each forces different outputs with probability at least $1/3$.
Thus the long run exceeds $q$ calls with probability at least
$1/3-o(1)$.

This proves the three lower bounds. For two binders ordinary
iteration takes at most $(n+1)^2$ full calls. With named states
a logarithmic gap remains even without corruptions at bounded error.

\subsection{Recovering from false answers}

We finish the two sharp bounds of Theorem~\ref{thm:lower}.
Repeating each query would multiply the cost by $2L+1$.
Instead we recheck only the evidence for states already added.
One call can certify a whole addition even when finding it took $n$.

Write $G$ for the map of the outer least iteration.
Keep a stack of strict additions $Y\gets Y\cup A$, starting
at $\varnothing$. In the chosen-bit case take a singleton $A$
and check $A\subseteq G(Y)$ directly. In the unnamed case
$G(Y)=\nu X.f(X,Y)$. Here check $A\subseteq f(A,Y)$.
This implies $A\subseteq G(Y)$ and holds for $A=G(Y)$.
Thus a valid stack stays inside $W$ by induction.
The reverse inclusion follows as soon as $G(Y)\subseteq Y$.

Allow a string of finish marks above the additions.
Each mark asserts this last inclusion at the same $Y$.
Perform the following round.
\begin{enumerate}
\item Recheck every addition at its original set. On a failure
pop one top item, even if the failure was deeper, and end the round.
\item Compute $G(Y)$ by scanning the rows or iterating from $U$.
Cap iteration at $n+1$ calls, taking the last iterate.
If the result lies in $Y$, push one finish mark and end the round.
\item Otherwise pop a finish mark if present. If none is present
push an addition, using one new member in the chosen-bit case
and the entire computed set in the unnamed case.
\end{enumerate}
Stop at $L+1$ marks. At least one of these marks was pushed
in a round with no false reply. The additions below it have
not changed since. Hence the answer is correct.

Let $p$ be the length of the longest valid prefix, counting
a mark only when its assertion is true. For total length $\ell$,
the quantity $2p-\ell$ increases by one in each honest round.
Indeed a valid stack grows by a valid item, while an invalid
stack loses its top. Any other round loses at most one unit.
The length never exceeds $n+L+1$, so at most $n+3L+1$
rounds occur. Each costs at most $2n+1$ calls. Together with
the chain argument of Section~\ref{sec:match}, this proves
the claimed order, with polynomial work in $n+L$.

\section*{Contributions and review}
The author chose the problem and directed the research.
OpenAI coding agents developed proofs, tested examples, checked
related work and wrote the manuscript. Claude Opus 5.5 reviewed
selected arguments. Claude and Gemini also critiqued the
research direction from summaries. These reviews are by AI systems. Independent
human mathematical review is pending.

\appendix
\section{Searching with two entries}\label{sec:engine}

We give a direct proof of the search step in Section~\ref{sec:search},
following the two-entry method of~\cite[Section 3]{asadi}.
We work on the supports themselves, so the overrides are unnecessary.
Recall that $B=Q^{r+1}$. A single run has to meet the bounds of
every true support, without knowing any of them.

\subsection{How two entries can help}

Suppose a proposed price $y$ has too large a maximum surplus.
If a second price $x$ lowers that maximum, every row above the
new maximum at $y$ has moved in the desired direction. In fact,
if $d_i(y)\ge D(x)$ then $d_i(y)\ge d_i(x)$. Strict inequality
gives the direction from the movement. In case of equality $i$
maximizes at $x$ and its label gives the direction.
This explains the feedback rule
\begin{equation}\label{eq:feedback}
 v_i=\begin{cases}
 \operatorname{sign}(x_i-y_i)&x_i\ne y_i,\\
 L_i(x)&x_i=y_i .
 \end{cases}
\end{equation}
We will choose $x$ recursively. The aim is to make this feedback
reliable on nearly a third of a distribution on the true support.
Two independent samples then hit a reliable row with probability
greater than one half.

\paragraph{What the algorithm maintains.}
An entry consists of a state $i$ and an integer
$b\in[-B,B]$. Keep all guesses of a sign $h$ and two ordered
entries, with repetition. A guess has an additional option worth
zero or the surplus of a third entry at a designated ancestor
price. This option lets a guess ignore small errors. We specify
the ancestor by its depth. A guess naming an unavailable ancestor
is dormant and earns zero.

An active guess compares its two surpluses at $y$ with its
additional option. A maximizing entry offers $h v_i$ and a
maximizing additional option offers zero. The gain $g$ is
the smallest offer among the maximizers. This convention will
make ties harmless.

Each guess starts with wealth one. Section~\ref{sec:pricing}
proves that, given the history, we can post an integer price $y$
in polynomial time for which
\begin{equation}\label{eq:budget}
 \sum w g\ \le\ 10^{-3}\sum w
 \qquad\text{for every feedback vector }v.
\end{equation}
Here $w$ is the current wealth of a guess. We require this inequality even when both sums run only
over active guesses. The point of this requirement is that an
individual guess can grow only at the expense of others.

\subsection{The search}

Take the least positive odd $H$ with $(9/8)^H>n^2$.
Ancestor depths in the guesses range from $0$ to $H-1$.
Write $N$ for the initial number of guesses, so
$\log N=O(\log(2n)+\log B+\log(2H))$.
The root has depth zero. At depth $H$ return the coordinatewise
median of the $H$ ancestor posts, leaving all wealth unchanged.

An internal call runs an odd number $s$ of rounds. Take
$T=10^9+1$ rounds except at the root, where we use
$T(1+2\lceil\log_2 N\rceil)$. These deliberately loose constants
simplify the proof. Set $\eta=10^{-3}$ and $c=10^{-9}$.
In each round do the following.
\begin{enumerate}
\item Post $y$ satisfying~\eqref{eq:budget}. Send fraction $c$
of every wealth to a child call with $y$ appended to the path.
\item Let $x$ be the child's return. Obtain the labels at $x$
and form~\eqref{eq:feedback}.
\item Multiply the retained share of each active guess by
$u_0=(1+\eta g)/(1+\eta^2)$. Use $u_0=1$ on dormant guesses.
Add back the wealth returned by the child.
\end{enumerate}
Return the coordinatewise median of the $s$ child returns.
To see that total wealth never grows, apply~\eqref{eq:budget}
to the active guesses alone, as the pricing proof permits.
The normalization cancels their maximum aggregate gain.
The child also returns at most its input by induction.

\subsection{Why depth logarithmic in the number of states suffices}

The following distribution and threshold are for analysis only.
Fix one true support. At the root give it uniform mass $p$
and take threshold $t=0$. A call succeeds if its return $x$
has $D(x)\le t$. We explain how to pass a new pair $(p',t')$
to each child. The parent keeps its own pair for subsequent rounds.

Sort the true entries by decreasing $d_i(y)$, breaking ties
arbitrarily. Lay out their masses as intervals along $[0,1]$.
Multiply the first third by $3/2$ and the rest by $3/4$,
splitting the interval at the cut if necessary. This gives
total mass one.

If at most a third of the mass strictly exceeds $t$, call the
round light and keep $t'=t$. Otherwise call it heavy. In a heavy
round choose a point uniformly from $[8/25,1/3]$ and take
$t'$ to be the surplus at that point. Thus $t'>t$ and the
new threshold is represented by one of the allowed guesses.
The randomness selects a proof witness, never an algorithmic step.

Every row strictly above $t'$ receives the full boost.
Suppose the median at a leaf still violates its threshold
at row $i$. The row must exceed that final threshold on more
than half the ancestor posts. Thresholds never decrease,
so its final mass is at least
\[
 \frac1n\left(\frac32\cdot\frac34\right)^{H/2}>1 .
\]
Hence every leaf succeeds.

\subsection{What pays for a failed call?}

First suppose a child succeeds. Every true entry with
$d_i(y)\ge t'$ gives $hv_i=1$ by~\eqref{eq:feedback}.
Consider a guess formed by two independent draws from $p$
with their true entries and the parent's threshold rule.
In a light round its gain is nonnegative. In a heavy round,
at least $8/25$ of the mass is at or above $t'>t$.
If either draw hits this part, every maximizing option offers
one. Thus the mean gain is at least
\[
 1-2(1-8/25)^2>0.075.
\]
It suffices that \emph{one} possible choice of the new threshold
makes the child succeed. The feedback and the parent's gain
do not depend on that choice.

The remaining case is a child that fails for every allowed
threshold. Its own correct guesses may differ from the parent's.
We need to be able to charge their gains to guesses already
counted at the parent.

\paragraph{Allowing for a new threshold.}
Give the two-draw distribution just used mass one. At depth
$\ell$, for each $0\le k<H-\ell$ add mass $75\cdot 2^{-k}$
on the same two draws with an independent third draw from $p$
naming depth $\ell+k$. These extra guesses are dormant here.
The resulting measure $\pi$ has mass at most $151$.

For the child's measure $\pi'$ we have, on each guess,
\begin{equation}\label{eq:transfer}
 \Exp[\pi']\le 8\pi .
\end{equation}
Indeed two draw probabilities grow by at most $(3/2)^2$.
A new threshold selects row $i$ with probability at most
$75p_i$, since the sampling interval has length $1/75$.
This is covered by the extra mass for $k=0$. For a still
future threshold the weight doubles and three draw probabilities
grow, costing at most $2(3/2)^3<8$. An inherited threshold
costs only the two draws.

\paragraph{Keeping the child's gain.}
For each guess write $u$ for its wealth ratio across a whole
call and $u'$ for the ratio relative to that child's own starting wealth. A single round
multiplies wealth by $(1-c)u_0+cu'$. Since $u_0<2$, its
logarithm is at least
\begin{equation}\label{eq:split}
 \log(1-c)+\log u_0+\log(1+cu'/2).
\end{equation}
Here and below unmarked logarithms are natural. The last term
is always nonnegative, even when the child loses nearly everything.

We claim that a failed internal call of $s$ rounds satisfies
\begin{equation}\label{eq:failure}
 \int \log(1+cu/2)\,d\pi
 \ \ge\ 0.00002s-151\cdot22>10.
\end{equation}
Induct upwards, using the fact that leaves cannot fail.
If every possible child threshold fails, apply the induction
hypothesis for each choice and average. By~\eqref{eq:transfer}
the integral of the last term in~\eqref{eq:split} against
$\pi$ exceeds $10/8$. This more than pays for any local loss.

For clarity, $\log u_0\ge\eta g-3\eta^2$ on active guesses
by $\log(1+z)\ge z-z^2$ for $|z|\le 1/2$.
Only mass one is active in $\pi$. Thus the last two terms
of~\eqref{eq:split} together integrate to at least
$0.075\eta-3\eta^2$ in every heavy round and in every
light round with a failed child. In all other rounds they
give at least $-3\eta^2$.

A strict majority of light rounds with successful children
would put the median on the correct side of every coordinate
bound. In a failed call at least half the rounds therefore
give the stronger estimate. Adding the round logarithms yields
\[
 \int\log u\,d\pi
 \ge s\bigl(0.075\eta/2-3\eta^2-302c\bigr)
 >0.00002s .
\]
We used $\log(1-c)\ge-2c$. Passing to the left side
of~\eqref{eq:failure} loses at most $151\log(2/c)<151\cdot22$.
This proves the induction.

At the root every ratio is at most $N$ by the total wealth
bound. Hence the same integral is at most $151\log(1+N)$,
contradicting~\eqref{eq:failure} for the root's round count.
The single run succeeds for each true support separately.
The signs of its return recover $W$.

\section{Computing the prices}\label{sec:pricing}

There are two problems to solve. Even with an explicit list
of guesses, one price must work against every possible reply.
And if we listed all guesses, even the range of one height
could cost exponential time. We solve the first problem exactly
and the second by preserving comparisons.

\subsection{Balancing an explicit list}

We use the balanced assignment argument
of~\cite[Lemma 9.10]{hm}. Discard dormant guesses for this calculation. Give the extra
option index $0$ and price $y_0=0$. If its score is $t$, take
$b_0=ht$. Thus all three scores have the form $h(b_i-y_i)$,
where the entries belong to the particular guess. Different
entries at one index remain distinct options.

Clear denominators and think of each unit of wealth as a copy.
Assign one option to each copy, balancing positive and negative
counts at every nonzero index. Initially all copies can take
option zero. Maximize the sum of the assigned values $h b_i$.

For a positive copy assigned to $i$, draw a directed edge
$i\to j$ of length $b_j-b_i$ for a move to $j$.
For a negative copy reverse the edge and use length $b_i-b_j$.
These lengths are the improvements before pricing. A simple
directed cycle implements a balanced change. Each copy is used
at most once since its edges have a common tail or a common head.
Thus an optimal assignment has no positive cycle. Conversely,
the moves to any better assignment would decompose into cycles,
by balance also at zero.

Let $p_i$ be the greatest length of a path ending at $i$,
allowing arbitrary starts and empty paths. Deleting cycles
never decreases length. For every edge $i\to j$ of length $a$
we have $p_j\ge p_i+a$. At $y_i=p_i-p_0$ this says that the
assigned option maximizes the priced score for its copy.
The assigned offers sum to zero for every feedback by balance.
Taking the minimum at ties can only decrease the sum.

\paragraph{Large multiplicities.}
Process the bits of all multiplicities from high to low.
Doubling the current assignment preserves optimality because
it introduces no new moves. Add each new unit separately,
initially at zero. Only a cycle using the new unit can improve
the assignment. Take a best positive such cycle if there is one.
In the difference from any feasible assignment at most one
cycle can use the new unit, so this restores optimality.
For each possible new move, its best return path in the old
graph takes at most $n$ edges. Repeatedly relax all edges,
remembering the best lengths with at most one more edge
each time. Keep a shortest witness at ties. Counts per option
suffice. This takes polynomial time in the explicit encoding.

\subsection{Representing guesses by comparisons}

Fix the sign, the state indices and the threshold rule.
Only three integers remain unknown. Past comparisons of scores
compare entries or their pairwise differences with known
integers. There are at most six quantities, using one orientation
per difference. For each quantity split the integers at every
past comparison constant, retaining the constants as singleton
parts. Intersect the resulting conditions on all six quantities.
There are polynomially many cells because six is fixed.

All guesses in one cell had the same maximizing options and
hence the same gains. Replaying the history gives their common
wealth, including every split and recombination. We need only
the number of guesses in a cell and a representative.

\paragraph{Counting a cell.}
An intersection gives lower and upper bounds on each quantity.
For ordinary binary integers shift each unknown by $B$ to make
it nonnegative, shifting the corresponding constants as needed.
Read bits from low to high, trying all choices for the at most
three unknown bits in a column. For each inequality subtract
its two sides and keep the signed carry to the next column.
Use floor division by two, so each discarded bit is zero or
one. After the last column the sign of the carry distinguishes
negative from nonnegative differences. A strict inequality on
integers can first be made weak by changing its bound by one.

There are a constant number of inequalities and bounded carries.
Counting paths in this table counts the cell exactly, and following
a path with positive count recovers a witness. The same procedure
counts with a further upper bound on any quantity, so binary
search selects a specified rank, counting multiplicity.

\paragraph{Why representatives suffice.}
A single witness for a large cell could change every comparison
at the next price. Instead fix $\delta=10^{-3}$ and $m=6$.
In a cell of size $A$, for each quantity select the values at
ranks $s,2s,\ldots$ with
\[
 s=\max\{1,\lfloor\delta A/(2m)\rfloor\}.
\]
Keep those values as singletons and the intervening open parts
separately. Intersect the partitions and give one witness of
each nonempty piece its total wealth. The number of pieces per
cell is bounded by a constant.

For any proposed price, each quantity has at most one new
comparison boundary. Only the open part containing that boundary
can hide a change. It has fewer than $s$ entries, and none if
$s=1$. At most a fraction $\delta/2$ of the cell can therefore
give a different gain from its representative. Gains lie in
$[-1,1]$. Exact balancing of the representatives proves
\eqref{eq:budget} on the original active guesses, uniformly
over all feedback. The uniformity permits choosing the price
\emph{after} taking representatives.

\subsection{Bit cost}

The search depth is $O(\log(2n))$. The branching factor below
the root is an absolute constant, and the root count is polynomial
in $n+\log B$. Thus the total history has polynomial length.
Every update uses fixed rational factors. A common denominator
gains only a constant number of bits per round, since the child
is computed once and added to the retained share. Total wealth
bounds the numerators after scaling by that denominator.
Prices are differences of two path lengths of at most $n$
edges each. Edge lengths use entries and at most two ancestor
prices. Their bit length grows by $O(\log(2n))$ per depth
beyond the initial $O(\log B)$ bits. These estimates also
bound the cost of replay and of writing~\eqref{eq:price}.

\subsection{Computing with sparse powers}

For Corollary~\ref{thm:binary} we have $r=2d$. We cannot
afford to write even a single power $Q^r$ in full.
Each true entry is a sum of at most $n$ signed powers of two,
by the initial height and the gaps. Keep all descriptions by $n$
slots, each zero or a signed power with nonnegative exponent at most
$J=(2d+1)\log_2 Q$. This changes the guess count but keeps
$\log N$ polynomial in $n+\log(2d)$. Extra entries outside the
old range do no harm. The proof of search used only the presence
of the true guesses.

In the counting table also keep the number of unused slots for
each entry. At each column choose how many of these slots
contribute each sign. Weight the step by the multinomial number
of ways to choose the slots. Beyond $J$ the unused slots are
zero. Write the bounds as signed sums too. The carries are
bounded by twice the total number of terms plus two, since each
step adds at most the term count and divides by two.
There are still polynomially many states. A path difference
uses $O(n)$ entries and $O(1)$ ancestor prices: a simple path
visits the extra index zero at most once. Thus term counts
grow at most by a constant factor plus $O(n^2)$ per depth,
polynomial over logarithmically many depths.

Between columns mentioned by constants, split also at $J+1$.
On each resulting interval the transition matrix is fixed.
Apply its power by repeated squaring. Even partial counts are
bounded by the number of ways to allocate and sign the slots,
with polynomial bit length. To recover a witness bisect an
interval at a positive intermediate count. Skip any interval
where no slot was spent. At most $3n$ columns spend slots.

Finally, a rank value need not be recovered one bit at a time.
Add a sufficiently large power of two to make the quantity
nonnegative. A nonnegative sum of $l$ signed powers has at most
$l$ runs of ones. Add positive terms first, then subtract the
negative ones. Each carry or borrow creates at most one new run.
Recover a rank value from the high end. Given a prefix, count
below the midpoint to find the next bit. Binary search how
many repetitions of that bit still give a prefix containing
the requested rank. Such an interval has short endpoints since
a run of ones is a difference of powers. This implements all
rank selections. To compare two known sums move negative terms
across the inequality and carry equal powers until distinct.
These operations are polynomial in the short encoding.

\section{How much history must survive?}\label{sec:memory}

A price needs only one integer per state. What consumes space
is the history used to decide the next price. We first shorten
the history. Then we replace the assignment graph by repeated
scans, keeping only one vector of totals per scan.

Here $\widetilde O$ suppresses powers of $\log(2nd)$.
On named states we will use $\widetilde O(nd)$ bits, including
the query buffer. Section~\ref{sec:packing} turns this space
bound into a symbolic algorithm.

\subsection{A short description of the true heights}

We may change the heights in Section~\ref{sec:order} as long
as all list tests stay the same. For this construction replace the earlier base by
the least power of two $Q>16n$ in both the labels and the list.
Start every height at $B/2=Q^{r+1}/2$. The total absolute
offset on any path is at most $2n\sum_{j=1}^r Q^j<B/2$,
so all targets stay in the search range $[-B,B]$. Split the list at gaps of label $r$, then split
each piece at gaps of label $r-1$, and continue downwards.

At a split of label $j$, number the children from left to right.
Choose a largest child $z$ by number of states. In child $k$
add $2(z-k)Q^j$ to each height. Lower digits can change a
difference by less than $4nQ^j/(Q-1)$. Thus at the first split
separating two states the earlier height exceeds the later one
by strictly between $Q^j$ and $Q^{j+1}$. This is exactly the
comparison used in the list test.

Each nonzero digit moves a state to a piece at most half as
large. Guess heights with leading term $B/2$ and at most
$\lfloor\log_2 n\rfloor$ nonzero digits in $[-2n,2n]$ at
positions $1,\ldots,r$. Multiply by $h$ for the signed entry.
The number $N$ of guesses in Appendix~\ref{sec:engine} now
satisfies $\log N=O(\log(2n)\log(2nd))$. Every true entry
is present and writing one out takes $\widetilde O(d)$ bits.

\subsection{Restart the wealth, keep the prices}

Cut the recursion into bands of
$b=\lceil\log_2\log_2(4nd)\rceil$ levels. Each call starting
a band uses fresh unit wealth and the root round count.
Keep the posts on the path from the original root. They still
determine the threshold options and the median at a leaf.

At an edge into a new band the parent uses the child's answer
but treats the sent wealth as returned unchanged, setting
$u'=1$ in \eqref{eq:split}. All other updates are unchanged.

\begin{statementblock}{Lemma}{bands}{Success after a restart}
The return at the top of each band succeeds for every
distribution and threshold reachable on its path.
\end{statementblock}
\begin{namedproof}{Lemma}{bands}{Proof}
Work upwards from the leaves. Their proof uses only the path
of posts. At a boundary the child therefore succeeds for each
admissible choice of its new threshold, by induction.
In \eqref{eq:failure} the child term pays only when every such
choice fails. At the boundary we need only its nonnegativity.
All other steps are unchanged. The root contradiction applies
at the top of the band since its initial wealth is again $N$.
It applies separately to every reachable pair, without telling
the algorithm which pair to use.
\end{namedproof}

Write $s$ for the root round count. A band retains at most
$O(sT^b)$ rounds, a power of $\log(2nd)$, including completed
rounds of its internal descendants. Store each post and feedback
and discard the lower band's history as soon as its answer returns.
There are at most $H$ live bands. The total number of calls is at most
\[
 (H+1)T^H s^{1+\lceil H/b\rceil}.
\]
This is polynomial since $H=O(\log(2n))$ and $\log s=O(b)$.

\subsection{Posting a price from a stream}

Use successive scales as in~\cite[Section 9]{hm}. Fix one post
and normalize active wealth to total one. In each guess write
the scores as $b_j-a_j\cdot x$, where $a_j$ is a signed
coordinate vector or zero for the extra option. All nonzero
vectors in a guess have the same sign. Let $F(x)$ be the
weighted mean maximum score. A choice $p$ of a distribution
on options in each guess gives a mean score $A_p(x)$ and a
mean vector $d_p$. Thus $A_p$ has slope $-d_p$.

\paragraph{One cube.}
On $C=c+R[-1,1]^n$ we compute $c'\in C$ for which some
assignment $p$ satisfies
\[
 F(c')\le\min_{x\in C} A_p(x)+\gamma R .
\]
We need never store $p$. Start at $u_1=0$. At $c+Ru_t$ take
one maximizing option per guess, breaking ties in a fixed order, with mean vector $d_t$.
Set $u_{t+1}$ to $u_t+\gamma d_t$ clipped to the unit cube.
For any $u$ in that cube, clipping cannot increase distance
to $u$. Expanding squares and using $\|d_t\|_2\le1$ gives
\[
 \frac1M\sum_{t=1}^M d_t\cdot(u-u_t)
 \le \frac{n}{2M\gamma}+\frac\gamma2\le\gamma
 \qquad(M\ge n/\gamma^2).
\]
Take $c'$ to be the mean of the sampled prices and $p$ the
mean of the choices. The left side times $R$ is the mean
excess of the sampled maxima over those same choices at
$c+Ru$. Convexity of $F$ now gives the claim.

\paragraph{Halving the radius.}
Start at zero. Let $L\ge\lceil\log_2(2n)\rceil$ bound the
bit lengths of all intercepts, including ancestor options.
Start with radius $2^{L+40}(L+1)^2$ and halve down to the first
$R\le 1/(16n)$. For $J$ scales take a power of two $\gamma$
between $10^{-5}/J$ and $2\cdot10^{-5}/J$. Use each $c'$ as
the next center.

The extra option is independent of price, so $F\ge-2^L$.
Since $\min_C A_p=A_p(c)-R\|d_p\|_1$, the first cube gives
$\|d_p\|_1\le 2^{L+1}/R+\gamma\le2\gamma$.
Every scale leaves $F(c')-A_p(c')\le\gamma R$.
On the next cube this old affine lower bound gives
\[
 F(x)\ge F(c')-\gamma R-(R/2)\|d_p\|_1 .
\]
Comparing with the new cube inequality shows that the new
imbalance is at most $\|d_p\|_1+3\gamma$.

\paragraph{One rounding for every guess.}
At the last center the assignment puts weight at most $\gamma$
on options more than $1/(16n)$ below the maximum. Preserve
every closer option by adding a common shift in $[0,1)$
and taking floors, including at the extra coordinate zero.
Choose the shift from the $4(n+1)$ equally spaced grid points
so every shifted coordinate is farther than $1/(16n)$ from
an integer. Each coordinate rules out at most two points.
The extra coordinate rounds to zero.

Indeed, a score comparison tests a difference of coordinates
against an integer. A nonnegative excess stays nonnegative.
A deficit of at most $1/(16n)$ cannot straddle an integer
after the shift, so it rounds to equality. Thus every retained
option maximizes at the integer post. Taking the least offer
at ties gives mean gain at most $\|d_p\|_1+2\gamma<10^{-3}$
for every feedback. This proves \eqref{eq:budget}.

\paragraph{Space for a scan.}
To get $d_t$, use the comparison cells of Appendix~\ref{sec:pricing},
including comparisons at the current sample. Rational boundaries
on integer quantities reduce to integer bounds. For each sign,
choice of indices and threshold rule, scan one cell at a time.
Its population times its common wealth contributes to a single
coordinate or to none. Replaying only the current band determines
that wealth. Thresholds from older bands use the retained posts.

Count a cell by the same carry calculation in base $Q$, keeping
one counter per entry for the nonzero digits used. There are
polynomially many digit choices per column. In each of the
constantly many inequalities the carry is bounded by a constant,
since each digit is $O(Q)$ and we divide by $Q$ at every step.
Process signed constants digit by digit, with enough columns
to exhaust them. Two consecutive layers suffice. Even partial
counts have polylogarithmic bit length by the bound on sparse
descriptions. No representative list is needed.

The wealth numerators and their common denominator also have
polylogarithmic length, by the bit-cost argument applied to one
band. The normalization is the same throughout a post. Choose
$M$ as the next power of two above $n/\gamma^2$. Thus the
clipped iterates have one common denominator, the active
integer weight sum times the denominator of $\gamma$. Averaging
adds a factor $M$. Adding the center increments over dyadic
radii needs only the finest radius denominator in addition.
Since the radii sum to less than twice the initial radius,
the posted integer has $L+O(\log(2L))$ bits. Each intercept
uses at most one ancestor price and one target. Over $H$
depths the lengths stay $\widetilde O(d)$. Thus all vectors
fit in $\widetilde O(nd)$ bits, and each scan takes polynomial
time.

\subsection{A tape made of sets}\label{sec:packing}

The last step applies to any polynomial-time solver using
$mS(m,d)$ bits on $m$ named states. Take $S$ nondecreasing
and include the query buffer. With unnamed states we can use
$S(n,d)+O(\log(2n))$ sets and $O(\log(2nd))$ ordinary bits
for the simulation, up to a constant factor.

Use the partition of Section~\ref{sec:search}. Number the $m$
current blocks from zero and keep the binary digits of these
numbers as sets. Intersecting $O(\log(2m))$ bit sets
or their complements isolates any block. For example, with
three blocks a single register can store three unrelated bits.
\[
\begin{array}{c|ccc}
 \text{block number}&00&01&10\\ \hline
 \text{register contains the block}&1&0&1\\
 \text{tape position in register }j&3j&3j+1&3j+2
\end{array}
\]
To read a bit, intersect with its block and test emptiness.
To write, insert or remove the entire block. Division of a
tape address by $m$ selects the register and block. All scratch
tapes and the stack are stored this way. Only a fixed number of
head positions, addresses and loop counters remain outside the
sets. Even sequential access to the registers costs polynomial
time. The word may be read from the input tape.

Expand each query by $d$ unions of at most $m$ blocks each. If a reply splits a block,
give one part the next number and keep the old number on the
other. This requires only the block mask, the reply and the
number sets. Discard the tapes and restart. The lower and upper
block maps agree throughout the last run, so the answer is
correct by Section~\ref{sec:search}. There are at most $n$
runs. Applying this simulation with $S(m,d)=\widetilde O(d)$
proves the storage claim.

\subsection{A checkable answer without the old transcript}

The stored sets can also carry a proof. The extraction in
Section~\ref{sec:cert} prunes a supplied transcript. Here we
allow fresh queries and retain no transcript.

\begin{statementblock}{Corollary}{compact}{Two ordered certificates}
Within the same time and storage bounds we can output the
answer and two passing lists encoded by $O(\log(2nd))$ sets.
Given these sets, verification uses at most $n$ oracle calls.
\end{statementblock}

\begin{namedproof}{Corollary}{compact}{Proof}
On named states reconstruct the induction of
Lemma~\ref{thm:lists}. In each recursive call ask for the
part of the list on a specified subset of the current answer.
With no binders give that subset one rank. At a greatest
binder freeze the computed answer and descend once.
At a least binder compute the successive inner answers $Y_k$
by the small-space algorithm. Descend only for nonempty
intersections of the requested subset with
$Y_k\setminus Y_{k-1}$. Freeze the argument at $Y_{k-1}$
and join the resulting lists with gaps labelled by this binder.
Restriction preserves the largest intervening label, so these
are precisely the lists in the inductive proof. Run the same
procedure on the dual for the other side.

At each depth the requested subsets are disjoint. Hence there
are at most $n$ nonempty calls per depth, each making at most
$n+1$ evaluations. A depth-first traversal retains a constant
number of sets and counters per level plus one evaluator.
The frozen arguments are shared along the current path.

Store the side, block rank and label of the following gap at
each state, with zero marking the last block. One set per
binary digit suffices. Check that ranks on each side are
consecutive, with one legal gap label per nonfinal rank.
The reading rule of Section~\ref{sec:order} constructs one
tuple per rank. Check its entire block in one reply.

Include those checks before completing the simulation on
unnamed states, restarting on any split. A surviving rank
on the block numbers expands to a tie of all its members.
The checked tuples expand as well, so these sets certify
the answer on the original universe.
\end{namedproof}

\section{When legality breaks duality}\label{sec:legality}

Return to the lattice system with chosen-bit replies.
Suppose a join incorrectly tells us a mask is closed. The next
call may then ask for a right side at a mask that encodes no
lattice element. The price of noise depends on what happens
at this boundary.

A join always accepts any subfamily. There are two natural
conventions for a right side. Under the first it accepts any mask.
Replies off the domain are arbitrary and do not count toward
the budget of $L$ false bits. Under the second,
every mask submitted to a right side must be closed, even after
false replies. The lie budget is shared by joins and right sides.

\begin{statementblock}{Theorem}{legal}{The cost of enforcing legal inputs}
When any mask may be submitted, arbitrary ordered systems take
$O(N^2\log(2N)+NL)$ calls in polynomial space in $N+L$.
The same holds under strict legality if joins are reliable.

For a single fixed point the sharp worst-case costs are
\[
\begin{array}{lcc}
 & \text{least} & \text{greatest}\\
\hline
\text{Any mask or reliable joins}
  &\Theta(N^2+NL)&\Theta(N^2+NL)\\
\text{Strict legality, both oracles noisy}
  &\Theta(N^2(L+1))&\Theta(N^2+NL).
\end{array}
\]
The upper bounds in the table use deterministic polynomial work.
The lower bounds hold in worst-case expectation even at error
$1/3$. Under strict legality every execution must obey the rule.
\end{statementblock}

The asymmetry comes from the direction of a join. In a descending
sequence, once a bit is absent from a closure it stays absent.
An ascending sequence offers no such guarantee.

\subsection{One charge per batch}

Give pairs the product weights of Section~\ref{sec:match}. Clear denominators
and run the closed-mask batch on the resulting copies, starting
each batch at the top. Flag a list if any of its declarations
is refuted or a row contradicts it. Halve its weight just once
at batch end. Erase all flags and start afresh.

The counting proof needed only that the returned set $F$
is contained in the omitted bits. It guarantees that at least
a quarter of the pair weight is affected, even for arbitrary
replies. Thus $M$ falls by a factor at most $7/8$.
In a batch with no lies all visited masks are closed and true
lists with true declarations receive no flag. A single false
join may lead to many meaningless replies, but costs each true
list at most one halving. With reliable joins every visited
mask is legal regardless of the row replies.

The initial logarithm of the pair weight is $O(N\log(2N))$.
Stop below $2^{-2L}$ and use lists of weight at least $2^{-L}$.
The depth-$10N$ search still works, replaying the flag rule
on each pair with dyadic weights. This proves the first assertion.

\subsection{The three additive bounds}

On the Boolean lattice with singleton generators we can
simulate each join without a query. The chosen-bit lower bounds of
Theorem~\ref{thm:lower} therefore apply, also for greatest
fixed points by duality. Write $F$ for the right side on
closed masks and $C$ for closure.

\paragraph{Ascending when joins are reliable or any mask is allowed.}
Use the stack of Section~\ref{sec:lower}. On an empty stack,
read $C(\varnothing)$ and push it as the bottom item, even if
it is empty. End that round. A nonempty stack stores a chain
$Y_0\subsetneq\cdots\subsetneq Y_s$ followed by finish marks.

First check that every mask is closed. For each bit missing
somewhere, ask for it in the closure of the last mask omitting
it. An honest zero certifies its absence from every earlier closure.
Thus $N$ calls suffice for the entire chain. Complete this
check before asking any right side. If it fails, pop one item
and end the round.

Check each present bit of $Y_0$ in $C(\varnothing)$. In an honest round
closure then gives equality with the bottom. Check each bit
of $Y_i\setminus Y_{i-1}$ in $F(Y_{i-1})$. At a failed check
pop one item and end the round. Otherwise test the missing bits
of $Y_s$ in $F(Y_s)$. These three groups together cost $N$ calls.

If none is new, push a finish mark and end the round, stopping
at $L+1$ marks. If there are new bits, pop a mark if present.
With no mark, push the union of $Y_s$ and all new bits.
On a valid chain, $Y_i\subseteq F(Y_i)$ by induction,
so an honest extension gives exactly the closed mask $F(Y_s)$.
A proposed mask is checked before use in the next round.
An off-domain call can therefore occur only in a round already
charged for a false join. The valid-prefix argument gives at
most $N+3L+2$ rounds, including the bottom item.

\paragraph{Descending even under strict legality.}
Start at the top $Y$. For example, if a bit is absent from
$C(\{a,b\})$, it is absent from $C(\{a\})$ too. Thus a zero
reported at a larger argument is evidence at a smaller one. Keep separate
cumulative zero counts for each bit of $F$ and of $C$.
In either scan below, repeatedly ask for a bit until its first
one in the current round or until its count reaches $L+1$.
A count already at $L+1$ needs no more calls.

\begin{enumerate}
\item Scan the present bits of $Y$ in $F(Y)$. Remove from $Y$
all bits certified zero by their counts, calling the candidate
result $X$. Keep $Y$ unchanged for now.
\item If $X=Y$, record a finish mark at $Y$. Return $Y$ at
$L+1$ such marks. Otherwise scan the missing bits of $X$ in
$C(X)$. Adopt $Y\gets X$ only if all are certified zero.
On adoption discard the marks. Keep all zero counts in every
case.
\end{enumerate}

Both argument sequences are nonincreasing, including rejected candidates
$X$, since certified omissions persist. At least one zero in
each completed count is true. Hence every adopted mask is closed.
Inductively, $\nu F\subseteq F(Y)\subseteq X\subseteq Y$,
since after adoption $F(X)\subseteq F(Y)\subseteq X$.
In an honest round $X=F(Y)$, so either the scan certifies a
strict descent or the current mask is fixed and can never shrink.
At least one of the final marks is honest. There are at most $N$
descents, $L$ faulty rounds and $L+1$ honest marks.
Each round receives at most $2N$ ones. All rounds together
receive at most $2N(L+1)$ zeros.

\subsection{Why ascending can cost more}

For the upper bound compute the bottom by a join and iterate
the right side. Read every bit by a majority of $2L+1$ calls.
A strict step adds a generator, so $N+1$ iterations suffice.

For the lower bound take $t$ letters and $t$ dummy bits,
with $m=\lfloor t/8\rfloor$. Use the closed sets of the following
closure as a lattice, generated by the singletons. A mask with
at most $m$ letters closes to itself. Every other mask closes
to the top. Call the former masks small. A right side returns
the top unless the input is small and dummy-free. On these
useful inputs return the prefix of a list of $m$ distinct
letters through the first missing one, or the entire list
if none is missing. This is monotone and its least fixed
point is the list as a set.

Draw the list uniformly and write $P_k$ for its first $k$
letters as a set. Work on the honest execution. With probability
at least $2/3-1/(t-m+1)$ a useful input contains $P_{m-1}$.
Indeed, conditional on the first $m-1$ letters and the coins,
until such an input occurs all replies are independent of the
last letter. Without reaching it the solver can guess at most
one of its $t-m+1$ possibilities.

Fix $2\le k<m$ and a dummy $j$. On reaching $P_{m-1}$, consider the
\emph{first small right-side input containing $P_k$ and missing
$j$}, even if other dummies occur. It comes no later than the
first useful input containing $P_k$. On small masks modify the
closure to add $j$ whenever all of $P_k$ are present. The
singletons remain closed. On legal inputs take the old right
side followed by the new closure. All earlier right-side inputs
remain legal by the choice of this first input.

At least $L+1$ earlier replies must differ between these two
instances. Otherwise the second could imitate the first up to
this query, which would be illegal. Only replies about bit $j$
can differ. A right-side reply can contribute only if the old
output was exactly $P_k$, since no earlier useful input had
contained $P_k$. Thus each right-side call contributes to at most
one pair $(k,j)$. A join can contribute only on a small mask
containing $P_k$.

\paragraph{One check cannot anticipate many prefixes.}
For the analysis, expose the list through the first missing
letter on each useful input, keeping the longest prefix seen.
This reveals enough to answer every call. Conditional on this
history and the coins, the suffix remains uniform.

Suppose a small join tests a dummy bit when $p$ letters have
been exposed. It can contribute only for $k\ge p$. Otherwise
a previous useful input already contained $P_k$ and missed
every dummy. For $k=p+a$ the join mask must contain the next
$a$ letters. Without conditioning on future success, the
expected number of contributions from this call is at most
\[
 \sum_{a\ge0}\left(\frac{m}{t-m}\right)^a < 2 .
\]
This also covers joins made before the first useful input.
Summing over calls bounds the expected count by twice the
expected cost. On reaching $P_{m-1}$ we need at least
$t(m-2)(L+1)$ contributions. Taking $t=\lfloor N/2\rfloor$
and treating any extra bit as a dummy proves the lower bound
even on honest runs.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}